\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,pdftitle={Sharp control of an unknown time-dependent quantum reset rate},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm d}
\newcommand{\norm}[1]{\left\|#1\right\|}
\title{Sharp control of an unknown time-dependent quantum reset rate}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small\texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a qubit with a time-dependent positive reset rate and a fixed unknown equilibrium, we determine the optimal worst-case suppression of the affine translation by preset instantaneous unitary controls. With $N$ free dwells and a fixed positive Hölder modulus of exponent $\alpha$, deterministic error is of order $N^{-\alpha}$ and private randomized root-mean-square error is of order $N^{-\alpha-1/2}$. Joint discrete seed support $S$ and entropy $h$ impose the sharp penalty $N^{-\alpha}/\sqrt{\min(N,S,e^h)}$. In contrast, exact zero averaged translation needs only four equiprobable rotations, and no discrete controller can use less entropy than $\log4$. The lower bounds use an exact inverse from signed weight perturbations to admissible positive rates, not an additive approximation to the channel.
\end{abstract}

\section{Physical contract and optimal rates}
Group-based dynamical decoupling and randomized group paths are established control mechanisms \cite{VKrandom,VKbounded}. They do not by themselves determine the minimax effect of a genuinely unknown time-varying scalar reset rate under a fixed dwell budget. In this model, the propagation factor is scalar, while the affine term is a weighted sum of rotated vectors. The distinction between a single realized channel and its seed-averaged channel is essential.

Fix $T>0$, $0<\gamma_0<\gamma_1$, $s_0\in(0,1]$, $H>0$ and $0<\alpha\le1$. The unknown rate takes values in $[\gamma_0,\gamma_1]$ and has Hölder seminorm at most $H$. The unknown equilibrium is $\rho_s=(I+s\cdot\sigma)/2$ with $s\in\R^3$, $|s|\le s_0$. The physical generator is
\[
 \mathcal L_t(X)=\gamma(t)(\operatorname{Tr}(X)\rho_s-X).
\]
On an interval without controls its map is a convex mixture of identity and reset, with identity coefficient $\exp(-\int\gamma)$; in particular the evolution is completely positive, trace preserving and CP-divisible. Ideal instantaneous unitary controls may choose any $SO(3)$ Bloch rotation, with a closed final frame and at most $N$ positive free dwells of total length $T$. No feedback, information about the unknown rate or equilibrium, finite-width controls, or auxiliary bath control is allowed. Every piecewise constant rotation $R(t)$ is realized by relative $SU(2)$ pulses and a final inverse frame. Counting dwells is not counting pulses.

In the toggling frame the exact equation is $r'=-\gamma(t)r+\gamma(t)R(t)s$. Define
\begin{equation}\label{weight}
 w(t)=\exp\left(-\int_t^T\gamma(u)\dd u\right),\qquad a(t)=\gamma(t)w(t)=w'(t).
\end{equation}
Then
\begin{equation}\label{affine}
 r(T)=w(0)r(0)+U_R(\gamma,s),\qquad U_R=\int_0^T a(t)R(t)s\dd t.
\end{equation}
The exact target has the same actual homogeneous damping $w(0)$, with zero translation. We do not undo dissipation or estimate $w(0)$. The Euclidean Bloch displacement equals the trace norm of the difference in output states for every input (trace distance is one half of it).

For each hidden pair $(\gamma,s)$ the normalized error is $|U_R|/s_0$. For a private randomized schedule law, the hidden pair is fixed before the seed is drawn. Let $E_N^{\rm det}$ be the infimum worst deterministic error; $E_N^{\rm rms}$ and $E_N^{\rm mean}$ are the infima over private preset laws of the supremum over hidden pairs of the root mean square and expected realized norm, respectively. Write $E_N^{\rm rms}(S,h)$ for discrete seeds with support at most $S\ge1$ and Shannon entropy at most $h\ge0$ nats; absent caps are infinity. All asymptotic constants depend only on the fixed physical parameters.
\begin{theorem}\label{rates}
Uniformly in the discrete seed caps, for all sufficiently large $N$,
\begin{align}
 E_N^{\rm det}&\asymp N^{-\alpha},&
 E_N^{\rm rms}, E_N^{\rm mean}&\asymp N^{-\alpha-1/2},\
 E_N^{\rm rms}(S,h)&\asymp
 \frac{N^{-\alpha}}{\sqrt{\min\{N,S,e^h\}}}.\label{caps}
\end{align}
The same statements with $\alpha=0$ hold in the separate class of arbitrary bounded measurable rates in $[\gamma_0,\gamma_1]$, without a modulus constraint.
\end{theorem}
\begin{theorem}\label{mean}
The averaged channel admits exact zero translation with one dwell and a uniform four-valued discrete seed. Any countable discrete seed law that cancels averaged translation for every admitted rate and equilibrium, even with arbitrarily many dwells, has each atom at most $1/4$. Its support is at least four and its entropy at least $\log4$.
\end{theorem}
The first result concerns the magnitude of individual realized errors, not merely the norm of the averaged channel. In particular the unrestricted RMS rate requires $S\gtrsim N$ and $h\ge\log N-O(1)$ when the seed is discrete. The second result achieves exact cancellation of a different observable with constant resources.

\section{True weight perturbations}
The weight in \eqref{weight} has $|a|\le\gamma_1$ and $[a]_\alpha\le H+\gamma_1^2T^{1-\alpha}$. Conversely, put $\gamma_c=(\gamma_0+\gamma_1)/2$, $w_c(t)=e^{-\gamma_c(T-t)}$, $a_c=\gamma_c w_c$. For any sufficiently small continuous real $b$ in the $C^\alpha$ norm, define
\begin{equation}\label{inverse}
 a=a_c+b,\qquad w=w_c-\int_t^T b(u)\dd u,\qquad \gamma=a/w.
\end{equation}
The denominator is bounded below by $e^{-\gamma_cT}/2$ and $a>0$ if $\norm b_\infty$ is sufficiently small. Moreover
\[
 \gamma-\gamma_c=\frac{b-\gamma_c(w-w_c)}{w},\quad
 \norm{w-w_c}_\infty\le T\norm b_\infty,\quad
 [w-w_c]_\alpha\le T^{1-\alpha}\norm b_\infty.
\]
As $w$ is uniformly Lipschitz with a positive lower bound, the product and quotient estimates give
\[
 \norm{\gamma-\gamma_c}_\infty+[\gamma-\gamma_c]_\alpha
 \le C(\norm b_\infty+[b]_\alpha).
\]
A fixed sufficiently small norm therefore keeps $\gamma$ inside the rate interval and its seminorm at most $H$. By $w'=a=\gamma w$ and $w(T)=1$, the weight is exactly the weight of this reconstructed physical rate, not a first-order surrogate.

Partition $[0,T]$ into $m$ equal cells of length $l=T/m$. On cell $I_j$ set $b_j(t)=\eta d_j(t)^\alpha$, where $d_j$ is the distance to the boundary, and extend by zero. All signed sums $b_\epsilon=\sum_j\epsilon_j b_j$, $\epsilon_j\in\{-1,1\}$, obey
\[
 \norm{b_\epsilon}_\infty\le\eta(T/2)^\alpha,qquad
 [b_\epsilon]_\alpha\le 2^{1-\alpha}\eta .
\]
Indeed the fractional power is $\alpha$-Hölder on each cell; across cells the sum of distances is bounded by the separation and concavity gives the stated constant. Choose $\eta>0$ once, small enough for \eqref{inverse} for every partition and sign pattern. The cell masses are equal:
\begin{equation}\label{mass}
 A_l=\int b_j(t)\dd t=\frac{\eta l^{1+\alpha}}{2^\alpha(1+\alpha)}.
\end{equation}
These signs specify a common family of admissible positive physical rates. The normalized translation is exactly the baseline plus a linear sum in the signs, despite the nonlinear rate-to-channel map.

\section{Uniform control constructions}
Use the four proper rotations
\[
 G=\{I,\operatorname{diag}(1,-1,-1),\operatorname{diag}(-1,1,-1),
 \operatorname{diag}(-1,-1,1)\},\qquad \sum_{g\in G}g=0.
\]
Split into $K=\lfloor N/4\rfloor$ equal blocks of length $\tau=T/K$ and use the four frames in equal consecutive dwells on each. If $u_j$ is the block displacement divided by $s_0$, the constant part of the weight at the block's left end cancels. Thus $|u_j|\le C\tau^{1+\alpha}$. Triangle gives deterministic $O(N^{-\alpha})$.

Left-multiply the four frames on block $j$ by a uniform random $h_j\in G$. This changes its displacement exactly to $h_j u_j$. Independent, or pairwise independent, uniform labels obey
\[
 \E\Big|\sum_j h_j u_j\Big|^2=\sum_j|u_j|^2
 \le C K\tau^{2+2\alpha}.
\]
Each mean rotation vanishes and orthogonal rotations preserve lengths. This proves the unrestricted RMS upper and hence the expected norm upper by Cauchy--Schwarz.

For the joint caps put $B=\min(S,e^h)$. For $B<4$ use the deterministic schedule. Otherwise let $M=4^k$ be the largest such power not exceeding $\min(B,12K)$. On the seed space $\mathbb F_4^k$ use the uniform seed $x$. Choose $J=\min(K,(M-1)/3)$ pairwise nonproportional nonzero linear forms on this space, possible since the nonzero dual forms split into projective classes of size three. Each evaluation on $x$ is uniform, and every pair is independent because the two forms have rank two. Identify the field values with $G$. Divide the $K$ blocks into $J$ nonempty groups with sizes $n_j$ differing by at most one and reuse each group's label on its blocks. This gives
\[
 \E|U_R/s_0|^2\le C\tau^{2+2\alpha}\sum_{j=1}^J n_j^2
 \le C'\tau^{2+2\alpha} K^2/J.
\]
Since $M>\min(B,12K)/4$ and $J\asymp\min(K,B)$, this is $O(N^{-2\alpha}/\min(N,B))$. The discrete support and entropy are $M$ and $\log M$, hence both caps are satisfied. This proof uses no additional randomness per block and no rate-dependent schedule.

\section{Minimax lower bounds}
For every schedule, including schedules with arbitrarily unequal dwells, use the same $m=2N$ cells from Section 2 and fix $s=s_0 e_3$. At most $N-1$ cell interiors contain a switch; at least $N+1$ have constant frame on their interiors. For the actual sign-indexed physical rate,
\[
 Y_\epsilon=U_R/s_0=Y_c+\sum_j\epsilon_j X_j,\qquad
 X_j=\int_{I_j}b_j(t)R(t)e_3\dd t.
\]
On each constant-frame cell $|X_j|=A_l$; on every cell $|X_j|\le A_l$.

\paragraph{Deterministic.} The spherical average of $|v\cdot X|$ over unit $v$ in $\R^3$ equals $|X|/2$. Thus some unit $v$ has $\sum_j|v\cdot X_j|\ge(N+1)A_l/2$. Use the signs of those scalar products and their overall negatives (arbitrary choices for zeros). The larger of the two normalized errors is at least the projected half-difference, giving $cN^{-\alpha}$ by \eqref{mass}. This argument applies to a fixed schedule.

\paragraph{Private seed.} Choose independent uniform signs in the same finite family of actual rates prior to the schedule draw. For every fixed schedule,
\[
 \E_\epsilon|Y_\epsilon|^2=|Y_c|^2+\sum_j|X_j|^2\ge (N+1)A_l^2.
\]
Averaging over any schedule law gives at least one fixed rate whose schedule RMS is at least $\sqrt{N+1}A_l$, regardless of the seed distribution. For the expected realized norm, put $Z=\sum\epsilon_jX_j$ and $V=\sum|X_j|^2$. Symmetry gives $\E|Y_c+Z|\ge\E|Z|$. Direct expansion yields
\[
 \E|Z|^4=V^2+4\sum_{i<j}(X_i\cdot X_j)^2\le3V^2 .
\]
The second-moment inequality applied to $|Z|^2$ gives $\Pr(|Z|\ge\sqrt{V/2})\ge1/12$: indeed Cauchy--Schwarz bounds the expectation on that event below by $V/2$ and above by $(3V^2\Pr)^{1/2}$. Hence $\E|Z|\ge\sqrt{V/2}/12$. Average over the schedule law and extract one fixed physical rate as before. Both private lower bounds are $cN^{-\alpha-1/2}$, not bounds for an adversary who observes the seed.

\paragraph{Discrete caps.} For a countable discrete law take its largest atom $p_{\max}$, which exists. Select one physical rate giving deterministic error $cN^{-\alpha}$ for that atom's known schedule. On the entire private law that same fixed rate gives RMS at least $c\sqrt{p_{\max}}N^{-\alpha}$. Since $p_{\max}\ge1/S$ and $h\ge H_{\rm seed}\ge-\log p_{\max}$, the private lower bound together with this atom lower gives
\[
 E_N^{\rm rms}(S,h)\ge c' N^{-\alpha}
 \max\{N^{-1/2},S^{-1/2},e^{-h/2}\}.
\]
This proves \eqref{caps}. The heavy-atom argument is for RMS and gives no identical assertion about finite-cap expected norm.

For bounded measurable rates without a modulus, \eqref{inverse} is valid with only small sup norm. Take constant signed weights on cells, with $A_l=\eta l$. In the upper bounds each $|u_j|\le C\tau$ by the uniform weight bound. Every counting and averaging argument remains valid with $\alpha=0$. This is a separate prior, not a limit in which the positive Hölder constant is uniform. Similarly no assertion is made for a singleton rate or $H=0$.

\section{Exact ensemble cancellation and minimal seed}
For the uniform one-dwell choice in $G$, the mean rotation vanishes identically, and \eqref{affine} gives an exactly translation-free averaged channel with the original scalar damping. Conversely, suppose a countable discrete law exactly cancels averaged translation for every allowed world. The full equilibrium ball implies
\[
 \int_0^T a(t)M(t)\dd t=0,\qquad M(t)=\E R(t).
\]
For every smooth compactly supported real test function $\psi$, both $a_c$ and $a_c+\lambda\psi$ arise from legal rates by \eqref{inverse}, for sufficiently small nonzero $\lambda$. Subtraction yields $\int\psi M=0$, so $M(t)=0$ almost everywhere. Choose a time outside the null set and write $0=\sum_i p_iR_i(t)$ for the countable seed weights. Since $R_i^TR_j\in SO(3)$ has trace at least $-1$,
\[
 0=\sum_j p_j\operatorname{Tr}(R_i^TR_j)
 \ge3p_i-(1-p_i)=4p_i-1.
\]
Thus $p_i\le1/4$ for each atom and $H_{\rm seed}\ge\log4$. The four uniform rotations attain both constraints. This proves Theorem~\ref{mean}, including the bounded measurable class. For a single known equilibrium direction the prior would be smaller; two rotations could send that direction to opposite vectors. The universal ball prior is indispensable.

\section{Scope}
The two optimal laws quantify the difference between minimizing realized channel error and removing the averaged translation. Exact ensemble cancellation says nothing about realized suppression at fixed dwell count. The sharp lower bound depends on a fixed positive amount of rate variation, so it does not apply to a constant unknown rate or a joint shrinking-modulus asymptotic. Random group paths and bounded controls have broader established theories \cite{VKrandom,VKbounded}; here the scalar homogeneous part eliminates product remainders, and the exact inverse supplies a physical lower-bound family for the unknown rate. The theorem does not extend automatically to anisotropic or arbitrary time-dependent Lindblad equations, feedback, finite pulse widths, confidence quantiles, or hardware. All calculations are for the stated physical affine reset, not a general model of quantum decoherence.

\paragraph{Use of AI.} This work was developed under the author's direction with extensive assistance from OpenAI ChatGPT in mathematical research and manuscript preparation.

\end{document}